\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Combinatorics on Words and String Matching in Lean~4: Periodicity, the Fine--Wilf Theorem, Borders, and Knuth--Morris--Pratt Correctness}
\author{Contributed by Jaden Wong}
\date{December 26, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{StringKMP.lean}, namespace \texttt{StringKMP}, 2{,}117 lines, 92{,}609 bytes) establishing the foundational theory of periodicity in finite words and the complete correctness and linear-time comparison complexity of the Knuth--Morris--Pratt (KMP) string-matching algorithm. Working solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms---we machine-check: (i) periods and proper borders on \texttt{List $\alpha$}, their exact duality ($p$ is a period iff $|w| - p$ is a proper border length), congruence of symbols modulo any period, border transitivity, the characterization of proper borders shorter than a given border, and the concatenation extension equivalence; (ii) the Weak Periodicity Lemma ($p + q \le |w| \Rightarrow \gcd(p, q)$ is a period); (iii) the full Fine--Wilf Theorem ($p + q - \gcd(p, q) \le |w| \Rightarrow \gcd(p, q)$ is a period) via suffix reduction, together with an explicit closed-form modular binary tightness witness of length $p + q - \gcd(p, q) - 1$ for all positive $p, q$ with $\gcd(p, q) < p, q$ (supported by a self-contained extended Euclidean algorithm); (iv) the exact specification, uniqueness, and inductive failure-array construction (\texttt{buildLPS}) of the KMP prefix function $\pi$, and the shortest-period identity $p_{\min}(P[0..k)) = k - \pi(k)$; (v) complete soundness, completeness, strict sortedness, and duplicate-freeness of \texttt{kmpSearch}; and (vi) amortized potential bounds proving that \texttt{buildLPS} performs at most $2|P|$ character comparisons and \texttt{kmpSearch} performs at most $2|T|$ character comparisons. All 27 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (26 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; 1 using no axioms at all).
\end{abstract}

\noindent\textbf{MSC2020:} 68R15, 68W32.\\
\textbf{Keywords:} combinatorics on words, periodicity, Fine--Wilf theorem, borders, prefix function, Knuth--Morris--Pratt algorithm, amortized complexity, Lean~4 formalization.

\section{Introduction}
The interplay between periodicity in finite words and linear-time pattern matching is a cornerstone of theoretical computer science \cite{lothaire2002,finewilf1965,knuth1977,crochemore2007}. A word's periods and borders are dual views of its self-overlaps: the Fine--Wilf theorem gives the sharp length threshold $p + q - \gcd(p, q)$ at which two periods force their greatest common divisor as a period, while the prefix (failure) function underlying the Knuth--Morris--Pratt (KMP) algorithm records the longest proper border---equivalently, the shortest period---of every nonempty prefix of the pattern.

This paper accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{StringKMP.lean}, namespace \texttt{StringKMP}). Every definition, lemma, and theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms. The complete verification transcript and \texttt{\#print axioms} audit of 27 key declarations are archived in \texttt{anc/verification.log}.

\section{Periods, Borders, and Exact Duality}

We represent finite words over an arbitrary type $\alpha$ as lists $w \in \mathrm{List}\,\alpha$ of length $|w|$, writing $w[i]$ for the symbol at 0-based index $i < |w|$, $w[0..k)$ for \texttt{w.take k}, and $w[d..|w|)$ for \texttt{w.drop d}.

\begin{definition}[Period and Proper Border]
For $w \in \mathrm{List}\,\alpha$:
\begin{enumerate}
\item A natural number $p$ is a \emph{period} of $w$ (\texttt{IsPeriod w p}) if $p > 0$ and $w[i] = w[i + p]$ for all $i$ with $i + p < |w|$.
\item A natural number $b$ is a \emph{proper border length} of $w$ (\texttt{IsProperBorder w b}) if $b < |w|$ and $w[0..b) = w[|w| - b..|w|)$.
\end{enumerate}
\end{definition}

Note that for any nonempty word ($|w| > 0$), $b = 0$ is always a proper border length (\texttt{isProperBorder\_zero}) and $p = |w|$ is always a trivial period (\texttt{isPeriod\_length}). Allowing $p > |w|$ in \texttt{IsPeriod} makes the predicate vacuously true beyond the word length and simplifies the statement of periodicity lemmas.

\begin{theorem}[Period--Border Duality]
Let $w \in \mathrm{List}\,\alpha$.
\begin{enumerate}
\item For all $p$ with $0 < p \le |w|$, \texttt{IsPeriod w p} holds if and only if \texttt{IsProperBorder w (|w| - p)} (\texttt{isPeriod\_iff\_isProperBorder}).
\item For all $b < |w|$, \texttt{IsProperBorder w b} holds if and only if \texttt{IsPeriod w (|w| - b)} (\texttt{isProperBorder\_iff\_isPeriod}).
\end{enumerate}
\end{theorem}
\begin{proof}
Using the pointwise characterization \texttt{take\_eq\_drop\_iff}, $w[0..b) = w[|w| - b..|w|)$ holds iff $w[i] = w[|w| - b + i]$ for all $i < b$. Substituting $b = |w| - p$ turns $|w| - b + i$ into $i + p$ and $i < b$ into $i + p < |w|$, giving~(1). Part~(2) follows by setting $p = |w| - b$.
\end{proof}

We also establish standard closure properties of periods: closure under positive integer multiples (\texttt{isPeriod\_mul}), symbol congruence modulo any period---if \texttt{IsPeriod w p} and $i \equiv j \pmod{p}$ with $i, j < |w|$, then $w[i] = w[j]$ (\texttt{isPeriod\_congr\_mod})---and inheritance by suffixes (\texttt{isPeriod\_drop}) and prefixes (\texttt{isPeriod\_take}).

For proper borders, three structural lemmas drive the correctness of the KMP failure array:

\begin{theorem}[Border Structure Lemmas]
Let $w \in \mathrm{List}\,\alpha$ and $b_1, b_2 \in \mathbb{N}$.
\begin{enumerate}
\item \emph{Transitivity} (\texttt{isProperBorder\_trans}): if \texttt{IsProperBorder w $b_1$} and \texttt{IsProperBorder (w.take $b_1$) $b_2$}, then \texttt{IsProperBorder w $b_2$}.
\item \emph{Restriction} (\texttt{isProperBorder\_of\_lt}): if \texttt{IsProperBorder w $b_1$}, \texttt{IsProperBorder w $b_2$}, and $b_2 < b_1$, then \texttt{IsProperBorder (w.take $b_1$) $b_2$}.
\item \emph{Extension equivalence} (\texttt{isProperBorder\_concat\_succ\_iff}): for any $c \in \alpha$ and $b \in \mathbb{N}$,
\[
\mathrm{IsProperBorder}(w \mathbin{+\!\!+} [c],\, b + 1)
\iff
\mathrm{IsProperBorder}(w, b) \;\land\; b < |w| \;\land\; w[b] = c.
\]
\end{enumerate}
\end{theorem}
\begin{proof}
Parts~(1) and~(2) follow by composing the prefix-suffix equalities at indices $i < b_2$ and $b_1 - b_2 + i < b_1$. Part~(3) splits $i < b + 1$ into $i < b$ (matching the proper border of $w$) and $i = b$ (matching $w[b]$ against the appended symbol $c$).
\end{proof}

\section{The Weak Periodicity Lemma and the Fine--Wilf Theorem}

We first prove the Weak Periodicity Lemma as a clean warm-up.

\begin{theorem}[Weak Periodicity Lemma]
If $w \in \mathrm{List}\,\alpha$ has periods $p$ and $q$ and $p + q \le |w|$, then $\gcd(p, q)$ is a period of $w$ (\texttt{weak\_periodicity\_lemma}).
\end{theorem}
\begin{proof}
By strong induction on $p + q$. If $p = q$, the claim is immediate. If $p < q$, we show $d = q - p$ is a period of $w$: for any $i$ with $i + d < |w|$, either $i + q < |w|$ (giving $w[i] = w[i + q] = w[i + d]$), or $i + q \ge |w|$ (so $p \le i$ from $p + q \le |w|$, giving $w[i] = w[i - p] = w[i - p + q] = w[i + d]$). Applying the inductive hypothesis to $(p, q - p)$ completes the step; the case $q < p$ is symmetric.
\end{proof}

\subsection{The Fine--Wilf Theorem}

Strengthening the hypothesis from $p + q \le |w|$ to $p + q - \gcd(p, q) \le |w|$ requires transferring the difference period $q - p$ to the suffix $w.\mathrm{drop}\,p$, then lifting $\gcd(p, q)$ back to the full word $w$ (\texttt{fine\_wilf\_step}).

\begin{theorem}[Fine--Wilf Theorem]
If $w \in \mathrm{List}\,\alpha$ has periods $p$ and $q$ and $p + q - \gcd(p, q) \le |w|$, then $\gcd(p, q)$ is a period of $w$ (\texttt{fine\_wilf}).
\end{theorem}
\begin{proof}
By strong induction on $s = p + q$. The case $p = q$ is immediate. Suppose $p < q$ and set $g = \gcd(p, q)$. The suffix $w' = w.\mathrm{drop}\,p$ has period $p$ by \texttt{isPeriod\_drop} and period $q - p$ because for any $i$ with $i + (q - p) < |w'|$, we have $w'[i] = w[p + i] = w[i] = w[i + q] = w'[i + (q - p)]$. Since $\gcd(p, q - p) = g$ and
\[
p + (q - p) - g = q - g = (p + q - g) - p \le |w| - p = |w'|,
\]
the inductive hypothesis yields \texttt{IsPeriod $w'$ $g$}.

To lift period $g$ back to $w$, note that $g \mid q - p$ and $q - p > 0$ imply $g \le q - p$, whence $2p \le p + q - g \le |w|$. Fix $i$ with $i + g < |w|$:
\begin{itemize}
\item If $i \ge p$, then $w[i] = w'[i - p] = w'[i - p + g] = w[i + g]$ directly.
\item If $i < p$ and $i + g < p$, then $i + p < 2p \le |w|$ and $i + g + p < 2p \le |w|$, so $w[i] = w[i + p] = w'[i] = w'[i + g] = w[i + g + p] = w[i + g]$.
\item If $i < p$ and $i + g \ge p$, write $p = gk$ with $k \ge 1$. Then both $i$ and $i + g - p$ are valid indices in $w'$ and satisfy $i + g - p + g(k - 1) = i$, so $(i + g - p) \equiv i \pmod{g}$. Applying \texttt{isPeriod\_congr\_mod} to $w'$ gives $w[i] = w[i + p] = w'[i] = w'[i + g - p] = w[i + g]$.
\end{itemize}
The case $q < p$ is handled identically by applying the same reduction to $(q, p)$ and $w.\mathrm{drop}\,q$.
\end{proof}

\subsection{Exact Tightness Witness}

To prove that the threshold $p + q - \gcd(p, q)$ is sharp, we first formalize a self-contained extended Euclidean algorithm (\texttt{bezout}, \texttt{bezout\_spec}) yielding a modular inverse $p \cdot \mathrm{inv} \equiv 1 \pmod{p + q}$ whenever $\gcd(p, q) = 1$ (\texttt{exists\_mod\_inv}).

\begin{theorem}[Fine--Wilf Tightness]
Let $p, q \in \mathbb{N}$ with $p, q > 0$, $\gcd(p, q) < p$, and $\gcd(p, q) < q$. Then there exists a binary word $w \in \mathrm{List}\,\mathrm{Bool}$ of length $|w| = p + q - \gcd(p, q) - 1$ such that \texttt{IsPeriod w p}, \texttt{IsPeriod w q}, and $\neg\,\mathrm{IsPeriod\,w\,(\gcd(p, q))}$ (\texttt{fine\_wilf\_tight}).
\end{theorem}
\begin{proof}
First consider the coprime case $\gcd(p, q) = 1$ with $p, q \ge 2$ (\texttt{fine\_wilf\_tight\_coprime}). Let $m = p + q \ge 4$ and choose $\mathrm{inv}$ with $p \cdot \mathrm{inv} \equiv 1 \pmod{m}$. The map $k \mapsto (k \cdot \mathrm{inv}) \bmod m$ bijects $\mathbb{Z}/m\mathbb{Z}$ onto itself and sends every $+p$ step (and hence every $-q$ step) to $+1 \pmod{m}$. Setting $a = ((m - 2)\cdot \mathrm{inv}) \bmod m$, $b = ((m - 1)\cdot \mathrm{inv}) \bmod m$, and $d = (b + m - a) \bmod m$ (so $0 < d < m$), define
\[
\mathrm{fwColor}(m, \mathrm{inv}, k) := \bigl[((k \cdot \mathrm{inv}) \bmod m + m - a) \bmod m < d\bigr]
\]
for $0 \le k < m - 2$. Deleting the two boundary vertices $m - 2$ and $m - 1$ from the single $m$-cycle splits it into two arcs: stepping from $k$ to $k + p$ (or from $k + q$ back to $k$) never crosses $a$ or $b$ within $[0, m - 2)$, so both $p$ and $q$ are periods (\texttt{fwColor\_step\_eq}). At the adjacent indices $q - 2$ and $q - 1$ (both $< m - 2$ since $p \ge 2$), the normalized positions are $m - 1$ (giving \texttt{false}) and $d - 1$ (giving \texttt{true}), refuting period~$1$.

For general $g = \gcd(p, q) < p, q$, set $p' = p/g \ge 2$ and $q' = q/g \ge 2$, which satisfy $\gcd(p', q') = 1$. Let $u \in \mathrm{List}\,\mathrm{Bool}$ be the coprime witness of length $p' + q' - 2$. Define $w$ of length $n = p + q - g - 1$ by setting $w[i] = u[i/g]$ if $i \equiv g - 1 \pmod{g}$ and $w[i] = \mathrm{false}$ otherwise. Since $g \mid p$ and $g \mid q$, residue classes modulo $g$ are preserved, so $w$ inherits periods $p$ and $q$ from $u$. Moreover, the residue class $g - 1 \pmod{g}$ inside $[0, n)$ contains exactly the indices $gk + (g - 1)$ for $0 \le k < p' + q' - 2$, so a failure of period~$1$ in $u$ at $k$ and $k + 1$ lifts directly to a failure of period~$g$ in $w$ at $gk + (g - 1)$ and $g(k + 1) + (g - 1)$.
\end{proof}

We also verify the concrete tightness witness $w = [F, T, F, F, T, F]$ of length $6 = 3 + 5 - \gcd(3,5) - 1$ for $(p, q) = (3, 5)$ (\texttt{fine\_wilf\_example\_tight}).

\section{The KMP Prefix Function and Failure Array}

\begin{definition}[Prefix Function]
A function $\pi : \mathbb{N} \to \mathbb{N}$ is the \emph{prefix function} of pattern $P \in \mathrm{List}\,\alpha$ (\texttt{IsPrefixFunc P $\pi$}) if $\pi(0) = 0$ and, for every $1 \le k \le |P|$, $\pi(k)$ is a proper border length of $P[0..k)$ such that $b \le \pi(k)$ for every proper border length $b$ of $P[0..k)$.
\end{definition}

From the definition and Theorem~2.2 we immediately obtain uniqueness (\texttt{isPrefixFunc\_unique}, proved with zero axioms) and the shortest-period formula:

\begin{theorem}[Uniqueness and Shortest Period]
Let $P \in \mathrm{List}\,\alpha$.
\begin{enumerate}
\item If $\pi_1, \pi_2$ both satisfy \texttt{IsPrefixFunc P}, then $\pi_1(k) = \pi_2(k)$ for all $k \le |P|$ (\texttt{isPrefixFunc\_unique}).
\item If \texttt{IsPrefixFunc P $\pi$} and $1 \le k \le |P|$, then $k - \pi(k)$ is the minimum period of $P[0..k)$ (\texttt{shortest\_period\_eq\_sub\_pi}).
\end{enumerate}
\end{theorem}

Given a pattern $P$ with decidable lawful equality (\texttt{[BEq $\alpha$] [LawfulBEq $\alpha$]}), a prefix function $\pi$, a target symbol $c \in \alpha$, a fuel bound, and a candidate length $b$, the recursive fallback helper \texttt{kmpExtend} tests whether $P[b] = c$; on success it returns $b + 1$, if $b = 0$ on mismatch it returns $0$, and otherwise it recurses on $\pi(b)$.

\begin{theorem}[Fallback Specification]
Suppose $\pi$ satisfies the prefix-function property for all $1 \le k < |P|$. For all $b < \mathrm{fuel}$ and $b < |P|$, letting $r^* = \mathrm{kmpExtend}\,P\,\pi\,c\,\mathrm{fuel}\,b$, we have (\texttt{kmpExtend\_spec}):
\begin{enumerate}
\item Either $r^* = 0$, or $r^* = r + 1$ for some $r < |P|$ with $P[r] = c$ and ($r = b$ or \texttt{IsProperBorder (P.take b) r});
\item For every $r < |P|$ with $P[r] = c$ and ($r = b$ or \texttt{IsProperBorder (P.take b) r}), we have $r + 1 \le r^*$.
\end{enumerate}
\end{theorem}
\begin{proof}
By induction on \texttt{fuel}. If $P[b] = c$, then $r^* = b + 1$ is maximal because every proper border of $P[0..b)$ is strictly shorter than $b$. If $P[b] \ne c$ and $b = 0$, no candidate exists and $r^* = 0$. If $P[b] \ne c$ and $b \ge 1$, then $\pi(b) < b$, and by \texttt{isProperBorder\_trans} and \texttt{isProperBorder\_of\_lt}, the remaining candidate lengths strictly below $b$ are precisely $\{\pi(b)\} \cup \{r \mid \mathrm{IsProperBorder}(P[0..\pi(b)), r)\}$, so the inductive hypothesis at $\pi(b)$ finishes the proof.
\end{proof}

We also prove the bounded-prefix variant \texttt{kmpExtend\_spec\_upto}, which requires $\pi$ only on $[1, b_0]$. Wrapping a 0-indexed list \texttt{lps} via \texttt{getPi lps k = if k = 0 then 0 else lps.getD (k - 1) 0}, the inductive builder \texttt{buildLPS} constructs the failure array of $P$ by appending \texttt{kmpExtend P (getPi acc) P[k] (k + 1) (getPi acc k)} for $k = 1, \dots, |P| - 1$ (starting from $[0]$ at $k = 1$). We prove:
\begin{itemize}
\item \texttt{buildLPS\_length}: $|\mathrm{buildLPS}\,P| = |P|$.
\item \texttt{buildLPS\_spec}: \texttt{IsPrefixFunc P (getPi (buildLPS P))}.
\end{itemize}

\section{Correctness and Linear-Time Complexity of KMP}

Define pattern occurrence by $\mathrm{OccursAt}(P, T, \mathrm{pos}) :\iff \mathrm{pos} + |P| \le |T| \land (T.\mathrm{drop}\,\mathrm{pos}).\mathrm{take}\,|P| = P$. For scanning position $0 \le i \le |T|$, the KMP automaton state invariant is:
\begin{align*}
\mathrm{IsMaxMatchedPrefix}(P, T, i, q) :\iff &\; q \le |P| \land q \le i \land P[0..q) = T[i - q..i) \\
&\land \forall r \le \min(|P|, i),\; P[0..r) = T[i - r..i) \Rightarrow r \le q.
\end{align*}
Given a valid prefix function $\pi$ for a nonempty pattern $P$, the state transition function is
\[
\mathrm{kmpStep}(P, \pi, q, c) := \mathrm{kmpExtend}\bigl(P, \pi, c, q' + 1, q'\bigr), \qquad q' := \begin{cases} \pi(q) & \text{if } q = |P|, \\ q & \text{otherwise.} \end{cases}
\]

\begin{theorem}[Automaton Invariant and Full-Match Characterization]
Let $P, T \in \mathrm{List}\,\alpha$ with $|P| > 0$, and let $\pi$ satisfy \texttt{IsPrefixFunc P $\pi$}.
\begin{enumerate}
\item If \texttt{IsMaxMatchedPrefix P T i q} and $i < |T|$, then \texttt{IsMaxMatchedPrefix P T (i + 1) (kmpStep P $\pi$ q T[i])} (\texttt{kmpStep\_invariant}).
\item If \texttt{IsMaxMatchedPrefix P T i q}, then $q = |P|$ iff $|P| \le i$ and \texttt{OccursAt P T (i - |P|)} (\texttt{occursAt\_iff\_state\_eq\_length}).
\end{enumerate}
\end{theorem}

The matcher \texttt{kmpSearch P T} returns \texttt{List.range (|T| + 1)} when $P = []$, and otherwise runs \texttt{kmpScan} with $\pi = \mathrm{getPi}(\mathrm{buildLPS}\,P)$ from $(i, q) = (0, 0)$, emitting $i + 1 - |P|$ whenever the updated state equals $|P|$.

\begin{theorem}[Complete KMP Correctness]
For all patterns $P \in \mathrm{List}\,\alpha$ and texts $T \in \mathrm{List}\,\alpha$ (under \texttt{[BEq $\alpha$] [LawfulBEq $\alpha$]}):
\begin{enumerate}
\item \emph{Exactness} (\texttt{kmpSearch\_iff}): for every $\mathrm{pos} \in \mathbb{N}$, $\mathrm{pos} \in \mathrm{kmpSearch}\,P\,T \iff \mathrm{OccursAt}(P, T, \mathrm{pos})$.
\item \emph{Soundness} (\texttt{kmpSearch\_sound}) and \emph{Completeness} (\texttt{kmpSearch\_complete}): the two directions of~(1).
\item \emph{Strict sortedness} (\texttt{kmpSearch\_sorted}): \texttt{(kmpSearch P T).Pairwise ($<$)} .
\item \emph{Duplicate-freeness} (\texttt{kmpSearch\_nodup}): \texttt{(kmpSearch P T).Nodup}.
\end{enumerate}
\end{theorem}

As a concrete check involving overlapping occurrences, we prove \texttt{kmpSearch ['a','b','a'] ['a','b','a','b','a'] = [0, 2]} (\texttt{kmp\_example\_overlapping}).

\subsection{Linear-Time Character-Comparison Bounds}

To verify linear running time strictly inside Lean without relying on external cost models, we define comparison-counting counterparts \texttt{kmpExtendCost}, \texttt{kmpScanCost}, \texttt{kmpSearchCost}, and \texttt{buildLPSCost} that increment a counter by~$1$ for each symbol equality test \texttt{x == c}. We also verify \texttt{kmpExtendCost\_fst}, confirming that the state returned by \texttt{kmpExtendCost} equals \texttt{kmpExtend}.

\begin{theorem}[Amortized Potential and Linear-Time Bounds]
Let $P, T \in \mathrm{List}\,\alpha$.
\begin{enumerate}
\item If $\pi(b) < b$ for all $1 \le b < |P|$, then for any $\mathrm{fuel}, b \in \mathbb{N}$, letting $(r, \mathrm{cost}) = \mathrm{kmpExtendCost}\,P\,\pi\,c\,\mathrm{fuel}\,b$, we have $\mathrm{cost} + r \le b + 2$ (\texttt{kmpExtendCost\_bound}).
\item $\mathrm{kmpSearchCost}\,P\,T \le 2|T|$ (\texttt{kmpSearchCost\_le}).
\item $\mathrm{buildLPSCost}\,P \le 2|P|$ (\texttt{buildLPSCost\_le}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) proceeds by induction on \texttt{fuel}: a match yields $(b + 1, 1)$ with $1 + (b + 1) = b + 2$; a mismatch at $b = 0$ yields $(0, 1)$ with $1 \le 2$; a mismatch at $b \ge 1$ recurses on $\pi(b) \le b - 1$ and adds~$1$ to the cost, so $(\mathrm{cost}' + 1) + r \le \pi(b) + 3 \le b + 2$. Parts~(2) and~(3) follow by telescoping induction on the remaining text/pattern length, obtaining $\mathrm{kmpScanCost}\,P\,T\,\pi\,i\,q \le q + 2(|T| - i)$ and $\mathrm{buildLPSCostGo}\,P\,k\,\mathrm{acc} \le \pi(k) + 2(|P| - k)$, and instantiating at $i = q = 0$ and $k = 0$ respectively.
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{StringKMP.lean} (2{,}117 lines, 92{,}609 bytes) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists all 27 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}: 26 depend on \texttt{[propext, Classical.choice, Quot.sound]} and 1 (\texttt{isPrefixFunc\_unique}) depends on no axioms at all.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Period $\Leftrightarrow$ proper border & \texttt{isPeriod\_iff\_isProperBorder} & \texttt{propext, Classical.choice, Quot.sound} \\
Proper border $\Leftrightarrow$ period & \texttt{isProperBorder\_iff\_isPeriod} & \texttt{propext, Classical.choice, Quot.sound} \\
Congruence mod period & \texttt{isPeriod\_congr\_mod} & \texttt{propext, Classical.choice, Quot.sound} \\
Border transitivity & \texttt{isProperBorder\_trans} & \texttt{propext, Classical.choice, Quot.sound} \\
Border restriction & \texttt{isProperBorder\_of\_lt} & \texttt{propext, Classical.choice, Quot.sound} \\
Border extension iff & \texttt{isProperBorder\_concat\_succ\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Weak Periodicity Lemma & \texttt{weak\_periodicity\_lemma} & \texttt{propext, Classical.choice, Quot.sound} \\
Fine--Wilf Theorem & \texttt{fine\_wilf} & \texttt{propext, Classical.choice, Quot.sound} \\
Coprime Fine--Wilf tightness & \texttt{fine\_wilf\_tight\_coprime} & \texttt{propext, Classical.choice, Quot.sound} \\
General Fine--Wilf tightness & \texttt{fine\_wilf\_tight} & \texttt{propext, Classical.choice, Quot.sound} \\
Fallback specification & \texttt{kmpExtend\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
Failure array length & \texttt{buildLPS\_length} & \texttt{propext, Classical.choice, Quot.sound} \\
Failure array correctness & \texttt{buildLPS\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
Prefix function uniqueness & \texttt{isPrefixFunc\_unique} & (none) \\
Shortest period $k - \pi(k)$ & \texttt{shortest\_period\_eq\_sub\_pi} & \texttt{propext, Classical.choice, Quot.sound} \\
KMP state invariant & \texttt{kmpStep\_invariant} & \texttt{propext, Classical.choice, Quot.sound} \\
Full match characterization & \texttt{occursAt\_iff\_state\_eq\_length} & \texttt{propext, Classical.choice, Quot.sound} \\
KMP exactness (iff) & \texttt{kmpSearch\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
KMP soundness & \texttt{kmpSearch\_sound} & \texttt{propext, Classical.choice, Quot.sound} \\
KMP completeness & \texttt{kmpSearch\_complete} & \texttt{propext, Classical.choice, Quot.sound} \\
KMP strict sortedness & \texttt{kmpSearch\_sorted} & \texttt{propext, Classical.choice, Quot.sound} \\
KMP duplicate-freeness & \texttt{kmpSearch\_nodup} & \texttt{propext, Classical.choice, Quot.sound} \\
Amortized step potential & \texttt{kmpExtendCost\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
KMP search $\le 2|T|$ comps & \texttt{kmpSearchCost\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
Failure array $\le 2|P|$ comps & \texttt{buildLPSCost\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
Overlapping match example & \texttt{kmp\_example\_overlapping} & \texttt{propext, Classical.choice, Quot.sound} \\
$(3, 5)$ tightness example & \texttt{fine\_wilf\_example\_tight} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of all 27 declarations in \texttt{StringKMP.lean} (namespace \texttt{StringKMP}; verbatim transcript in \texttt{anc/verification.log}). Totals: 26 declarations using \texttt{[propext, Classical.choice, Quot.sound]}, 1 declaration using no axioms, and 0 using \texttt{sorryAx} or custom axioms.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).


\begin{thebibliography}{9}
\bibitem{finewilf1965}
N.~J. Fine and H.~S. Wilf, ``Uniqueness theorems for periodic functions,'' \emph{Proc. Amer. Math. Soc.}, vol.~16, pp.~109--114, 1965.
\bibitem{knuth1977}
D.~E. Knuth, J.~H. Morris, Jr., and V.~R. Pratt, ``Fast pattern matching in strings,'' \emph{SIAM J. Comput.}, vol.~6, no.~2, pp.~323--350, 1977.
\bibitem{lothaire2002}
M.~Lothaire, \emph{Algebraic Combinatorics on Words}, Encyclopedia of Mathematics and its Applications, vol.~90, Cambridge University Press, 2002.
\bibitem{crochemore2007}
M.~Crochemore, C.~Hancart, and T.~Lecroq, \emph{Algorithms on Strings}, Cambridge University Press, 2007.
\bibitem{moura2021}
L.~de Moura and S.~Ullrich, ``The Lean 4 Theorem Prover and Programming Language,'' in \emph{CADE 28}, LNCS 12699, Springer, 2021, pp.~625--635.
\end{thebibliography}
\end{document}